\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={Dimension-free maximal inequalities for discrete lq balls at all radii},
pdfauthor={Ziming Wang},
pdfsubject={Discrete Hardy-Littlewood maximal functions on integer lattices},
pdfkeywords={dimension-free estimates, lattice points, sampling without replacement}
}
\allowdisplaybreaks
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\hh}{\mathbf h}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arx}[1]{arXiv: #1}

\begin{document}
\title{\bfseries\Large Dimension-free maximal inequalities
\mbox{for discrete $\ell^q$ balls at all radii}%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 42B25. Secondary 42B15, 11P21.\endgraf
\textit{Key words and phrases.}\ Discrete maximal functions, dimension-free estimates,
lattice points, sampling without replacement.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
For every real $1\le q<\infty$ and $1<p\le\infty$, the centered Hardy--Littlewood
maximal operator over all $\ell^q$ balls in $\Z^d$ is bounded on $\ell^p(\Z^d)$
with a constant depending only on $p$ and $q$. This answers the question of
Bourgain, Mirek, Stein and Wr\'obel \cite[after Theorem~2]{BMSW}.
Fix a small $\eta=\eta(q)>0$. For $R^q\ge\eta d$ we dominate the average by a positive kernel obtained
by smoothing an exponential weight in the energy variable. For $R^q<\eta d$
we expand the multipliers of signed permutation orbits about a product law.
Grouping balls by cardinality allows us to take the supremum without any
separation assumption on the values of $\sum_i|y_i|^q$.
}
\end{minipage}
\end{center}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Background and motivation}
A lattice ball can gain a large fraction of its points at a single radius.
For example, take $q=3/2$ and $d=4$, and measure the radius $R$ by $A=R^q$.
At $A=3$ the ball contains $73$ points. At $A=1+2\sqrt 2$ it acquires the
$48$ signed permutations of $(2,1,0,0)$, and at $A=4$ it acquires the $16$
sign choices of $(1,1,1,1)$. Restricting $A$ to the integers would miss the
average over the intermediate ball of $121$ points.

For continuous averages, Mirek, Niksi\'nski, Szarek and Wr\'obel \cite{MNSW}
proved dimension-free $L^p$ estimates for all unconditional convex bodies,
$1<p<\infty$. The discrete problem depends on the position of the lattice
relative to the body. Bourgain, Mirek, Stein and Wr\'obel
\cite[Theorem~2]{BMSW} constructed axis-parallel ellipsoids for which the
discrete maximal norm grows at least as fast as $(\log d)^{1/p}$.
They asked whether the norm stays bounded for the $\ell^q$ balls, with
$q$ fixed and finite.

Several results distinguish the size of the radii from the spacing between
them. For $q>2$, Kosz, Mirek, Plewa and Wr\'obel \cite{KMPW} proved the
estimate for all $R\ge ad$ with $a>0$ fixed and $1<p<\infty$.
Niksi\'nski \cite{N1} treated dyadic $R\le d^{1/q}$ for $1\le q<\infty$
and $2\le p\le\infty$. His results for $1$-symmetric bodies
\cite[Theorems~1.4 and~1.5]{N2} give, in particular, bounds in this latter
$p$-range over all dyadic radii and over all radii with $R^q\le d^{1-\varepsilon}$
for fixed $0<\varepsilon<1$. For $q=1$, Kosz, Niksi\'nski and Wr\'obel
\cite[Theorems~1.14, 1.15 and~1.17]{KNW} obtained bounds for $R\ge cd^{3/2}$
with $c>0$ and $1<p<\infty$, as well as bounds for $R\le d^{1-\varepsilon}$
and for dyadic radii when $2\le p<\infty$.

For Euclidean balls, Jin and Su \cite{JS}, Mao \cite{Mao}, and Hormozi,
Niksi\'nski and Wr\'obel \cite{HNW} proved the full maximal inequality.
A common feature is the use of high-order approximations involving
normalized sampled Gaussians, whose maximal inequality was proved in \cite{MSWg}.
The order matters for $p$ near one, since interpolation then retains only
a small fraction of the decay of an $\ell^2$ error. For cubes the full
inequality was proved by Mirek, Szarek and Wr\'obel \cite{MSWc}.

\subsection{Main results}
For $A\ge0$ let
$$
\B_A=\left\{y\in\Z^d:\sum_{i=1}^d |y_i|^q\le A\right\},
\quad
M_A f(x)=\frac{1}{|\B_A|}\sum_{y\in\B_A} f(x-y).
$$
The strong form of Conjecture~1 of Kosz, Mirek, Plewa and Wr\'obel
\cite[(1.13)]{KMPW} asks for a dimension-free bound over all radii for
each $1\le q\le\infty$. We prove it for every finite $q$.

\begin{theorem}\label{th:main}
Let $1\le q<\infty$ and $1<p\le\infty$. There is a constant $C_{p,q}$ such that
for every integer $d\ge1$ and every $f\in\ell^p(\Z^d)$,
$$
\left\|\sup_{A\ge0}|M_A f|\right\|_{\ell^p(\Z^d)}
\le C_{p,q}\|f\|_{\ell^p(\Z^d)}.
$$
\end{theorem}

We use the same family of one-dimensional probability measures in two ways.
For $\lambda>0$, give $k\in\Z$ weight proportional to $\exp(-\lambda |k|^q)$. When
$A/d\ge\eta>0$, choose $\lambda$ so that the mean total energy is $A$.
The parameter $\lambda$ stays bounded. On the scale of the centered energy
a single smooth function then majorizes the weight that recovers the ball.

When $A/d$ is small, $\lambda$ can be arbitrarily large. We use the
product measure to locate the typical numbers of coordinates of each
magnitude. Conditional on these numbers, the magnitudes are sampled
without replacement. An expansion in centered sampling moments yields
an approximation of any prescribed order by products and their parity
modulations. The term of degree zero can be estimated over all scales
at once. The higher degrees have summable coefficients on dyadic blocks.
Our constants may grow with $q$.

\subsection{Organization}
Section~\ref{sec:lemma} gives a maximal estimate for smooth families of positive
kernels. We apply it in Section~\ref{sec:dense} to the majorant for $A\ge\eta d$
and in Section~\ref{sec:sparse} to the product measures for $A<\eta d$.
Section~\ref{sec:sparse} also selects representative balls and estimates
their exceptional sets. Section~\ref{sec:orbit} proves the expansion on
each typical orbit. In Section~\ref{sec:finish} we replace its coefficients
by finite differences and prove Theorem~\ref{th:main}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item The norm $\|\cdot\|_p$ on $\Z^d$ is taken with respect to counting
measure. We identify a summable kernel $T$ with the operator $Tf=T*f$.
\item The torus $\T^d=(\R/2\pi\Z)^d$ carries normalized Haar measure.
We take $\theta_i\in[-\pi,\pi)$ and write
$\widehat f(\theta)=\sum_{x\in\Z^d}f(x)e^{-ix\cdot\theta}$ for $f\in\ell^1$.
\item We write $X\lesssim Y$ if $X\le CY$ and $X\sim Y$ if both
$X\lesssim Y$ and $Y\lesssim X$. Constants may depend on $q$ and the
fixed parameters indicated in the argument. They are independent of $d$,
the radius and the frequency. All logarithms are natural unless a base is given.
\end{itemize}

\section{A maximal estimate for smooth families}\label{sec:lemma}

We need to take a supremum over a continuous parameter on every dyadic
interval. Polynomial interpolation will allow us to pay for the number of
sample points using only derivatives of the multiplier. The argument for
the sampled operators follows the approach of Mirek, Stein and Zorin-Kranich
\cite{MSZ}. See also the treatment of normalized sampled Gaussians in \cite{MSWg}.

Let $P_t$ be the Poisson probability kernel with
$$
s(\theta)=\left(\sum_{i=1}^d\sin^2(\theta_i/2)\right)^{1/2},
\quad \widehat P_t(\theta)=e^{-t s(\theta)},
\quad S_k=P_{2^k}-P_{2^{k+1}}.
$$
We use the dimension-free estimates
\begin{equation}\label{eq:pois}
\left\|\sup_{t>0}P_t|f|\right\|_b+
\left\|\left(\sum_{k\in\Z}|S_kf|^2\right)^{1/2}\right\|_b
\lesssim_b \|f\|_b,\quad 1<b<\infty,
\end{equation}
of Bourgain, Mirek, Stein and Wr\'obel \cite[Lemma~4.1 and (4.8)]{BMSW}.
Here $\theta=2\pi\xi$ in their notation. We take consecutive differences
in the order for which $\sum_k S_k f=f$ in $\ell^2$. Indeed the sum
telescopes, and $s(\theta)>0$ almost everywhere. Reversing the order
leaves the square function unchanged.

Set $g(z)=\min(z,z^{-1})$ for $z>0$ and $g(0)=0$.
\begin{lemma}\label{le:boot}
Let $1<p\le2$, set $p_0=2p/(p+1)$ and choose an integer $m\ge2$ such that
\begin{equation}\label{eq:order}
\frac{(p-1)(m-1)}{2}>\frac{2-p}{p_0}.
\end{equation}
For $k$ in a subset of $\Z$ and $0\le u\le1$, let $T_{k,u}$ be
nonnegative kernels of masses $a_{k,u}\le H$ with multipliers continuous
in $u$. Write $W_{k,u}=T_{k,u}-a_{k,u}P_{2^k}$.
Suppose $w_{k,u}=\widehat W_{k,u}$ is $C^m$ in $u$ and satisfies
$$
|w_{k,u}(\theta)|\le H g(2^k s(\theta)),\quad
|\partial_u^m w_{k,u}(\theta)|\le H.
$$
Then $\|\sup_{k,u}|T_{k,u}f|\|_p\le C_{p,m}H\|f\|_p$.
\end{lemma}

\begin{proof}
By homogeneity take $H=1$, since $H=0$ gives zero kernels.
Fix a finite set $F$ of indices and an integer $L\ge0$. For $0\le l\le L$
let $D_l$ be the grid of mesh $2^{-l}/(m-1)$ on $[0,1]$, including the
endpoints. The grids are nested. Denote by $M$ the $\ell^p$ norm of the map
$$
f\longmapsto\max_{k\in F,\,u\in D_L}T_{k,u}|f|.
$$
This number is finite by the mass bound. We first use it to estimate any
choice $T_k=T_{k,u_k}$ with $u_k\in D_L$. For a finite sequence $(f_k)_{k\in F}$
set $G=(\sum_k|f_k|^2)^{1/2}$. We have
\begin{equation}\label{eq:vector}
\left\|\left(\sum_k|T_k f_k|^2\right)^{1/2}\right\|_{p_0}
\le M^{1/2}\|G\|_{p_0}.
\end{equation}
In fact, Cauchy--Schwarz with respect to each positive kernel gives
$$
\sum_k|T_k f_k|^2\le
\left(\sum_k T_k(|f_k|^2G^{p_0-2})\right)
\max_k T_k(G^{2-p_0}),
$$
with the weighted inputs defined to be zero on $\{G=0\}$. The first
factor has $\ell^1$ norm at most $\|G\|_{p_0}^{p_0}$. The second has
$\ell^p$ norm at most $M\|G\|_{p_0}^{2-p_0}$ since $(2-p_0)p=p_0$.
Take square roots and use $1/p_0=1/2+1/(2p)$. The same calculation for
$P_{2^k}$, with \eqref{eq:pois}, gives \eqref{eq:vector} for $W_{k,u_k}$
with constant $C_p(1+M)^{1/2}$.

On each interval of length $2^{-l}$ in the dyadic partition, let $I_l$
interpolate at the $m$ points of $D_l$ in that interval by a polynomial
of degree at most $m-1$. Set $I_{-1}=0$. For $v\in D_l$ and $j\in\Z$ write
$$
U_{k,l,v}=[(I_l-I_{l-1})W_{k,\cdot}](v),
\quad A_{j,l}f=\max_{k\in F,\,v\in D_l}|U_{k,l,v}S_{k+j}f|.
$$
On each fine interval the difference of the interpolants is a polynomial
of degree at most $m-1$. Its supremum is bounded by $C_m$ times the
maximum at the fine nodes, by rescaling the Lagrange basis to $[0,1]$.
The same basis expresses each $U_{k,l,v}$ as a sum of samples of $W$
with absolute coefficient sum at most $C_m$.

For fixed $v$, bound the maximum over $k$ by the square sum. Apply
\eqref{eq:vector} for $W$ to $f_k=S_{k+j}f$, then use \eqref{eq:pois}.
Summing the $p_0$-th powers over the $O_m(2^l)$ nodes gives
$$
\|A_{j,l}f\|_{p_0}\lesssim_{p,m}
2^{l/p_0}(1+M)^{1/2}\|f\|_{p_0}.
$$
For $l\ge1$ the increment at $v$ is the error of interpolation on the
parent interval. Subtracting the Taylor polynomial of degree $m-1$ at
its left endpoint bounds the multiplier of this error by $C_m2^{-ml}$.
At every level the coefficient bound also gives $C_m g(z)$, where
$z=2^ks(\theta)$. Multiplying the two bounds, with the trivial bound at $l=0$,
we get $|\widehat U_{k,l,v}|^2\lesssim_m 2^{-ml}g(z)$.

Since $|\widehat S_{k+j}|\lesssim g(2^j z)$, the frequency sum satisfies
$$
\sum_{k\in\Z}g(2^ks)g(2^{k+j}s)^2
=\sum_{k\in\Z}2^{-|k+a|-2|k+a+j|}
\le 2^{-|j|}\sum_{k\in\Z}2^{-|k+a+j|}
\lesssim 2^{-|j|}
$$
for $s>0$ and $a=\log_2s$. For $s=0$ the left side vanishes.
Plancherel's theorem and a square sum over $k,v$ now yield
$$
\|A_{j,l}f\|_2\lesssim_m 2^{-(m-1)l/2}2^{-|j|/2}\|f\|_2.
$$
Linearize the finite maximum by choosing one pair $(k,v)$ at each
point. Since $1/p=(2-p)/p_0+(p-1)/2$, interpolation gives
$$
\|A_{j,l}f\|_p\lesssim_{p,m}
(1+M)^{(2-p)/2}2^{-\sigma l}2^{-(p-1)|j|/2}\|f\|_p,
\quad \sigma=\frac{(p-1)(m-1)}2-\frac{2-p}{p_0}.
$$
Here $\sigma>0$ by \eqref{eq:order}. For $p=2$ we use the preceding
$\ell^2$ estimate directly.

For finitely supported $f$, insert $f=\sum_j S_{k+j}f$ for each $k$.
The series converges in $\ell^2$, hence pointwise after each fixed
convolution. Telescope the interpolants up to $I_L$, which equals the
original family on $D_L$. The polynomial bound on each fine interval
and the triangle inequality give
$$
\max_{k\in F,\,u\in D_L}|W_{k,u}f|
\le C_m\sum_{l=0}^L\sum_{j\in\Z}A_{j,l}f.
$$
The double sum converges in $\ell^p$ by the preceding bounds.
Restoring the Poisson term, applying the estimate to $|f|$ and using
density gives $M\lesssim_{p,m}1+(1+M)^{(2-p)/2}$.
The exponent is less than one, so $M$ is uniformly bounded.
For finite inputs continuity in $u$ follows by Fourier inversion
and dominated convergence. Let the grids become dense and $F$ exhaust
the index set. Increasing finite truncations of $|f|$ and monotone
convergence give the result for general $f$.
\end{proof}

In each application we intersect the range of $r$ with $[2^k,2^{k+1}]$
and let $\log r$ vary affinely with $u\in[0,1]$ over the resulting range.
Thus $\partial_u$ is a constant multiple of $r\partial_r$ with factor
at most $\log 2$. For $2<p<\infty$ the estimate at $2$ and the mass
bound at infinity suffice by interpolation of finite maxima.

\section{A positive majorant for large energies}\label{sec:dense}

\begin{proposition}\label{pr:dense}
For every $\eta>0$ and $1<p\le\infty$,
$$
\left\|\sup_{A\ge\eta d}|M_A f|\right\|_p\lesssim_{p,q,\eta}\|f\|_p.
$$
\end{proposition}

\subsection{Counting points near the mean}
For $r>0$ set
$$
U_r(k)=|k/r|^q,\quad Z_r=\sum_{k\in\Z}e^{-U_r(k)},\quad
\mu_r(k)=Z_r^{-1}e^{-U_r(k)},\quad b_r=\E_{\mu_r}U_r.
$$
We choose $r$ by $d r^q b_r=A$. Indeed, the derivative of
$r^q b_r=\E_{\mu_r}|k|^q$ with respect to $-r^{-q}$ is
$\Var_{\mu_r}(|k|^q)>0$. The mean tends to zero as $r\downarrow0$ and
to infinity as $r\to\infty$. For the latter limit, Riemann sums show
that the law of $k/r$ converges in moments to the probability measure
proportional to $e^{-|x|^q}\,dx$. The tails are uniformly small by
integral comparison. Thus $A\ge\eta d$ implies $r\ge r_0(q,\eta)>0$.

Throughout this section constants may depend on $q,\eta$. For $r\ge r_0$,
$$
Z_r\sim r,\quad b_r\sim1,\quad \sigma_r^2:=\Var_{\mu_r}(U_r)\sim1,
\quad \E_{\mu_r}U_r^a\lesssim_a 1\quad(a\ge0).
$$
The moment limits give these bounds for large $r$. Continuity and
strict positivity of the variance give them on the remaining compact
interval. Write $\D=r\partial_r$. Since $\D U_r=-qU_r$ and
$\D\mu_r=q(U_r-b_r)\mu_r$, every fixed logarithmic derivative of the
moments is bounded as well. Differentiation of these sums on compact
$r$-intervals is justified by a polynomial times $e^{-c|k|^q}$.

For $y$ distributed according to $\mu_r^{\otimes d}$, let
$W_r(y)=\sum_i(U_r(y_i)-b_r)$. We have
\begin{equation}\label{eq:be}
\Prob(-C<W_r\le0)\gtrsim d^{-1/2}
\end{equation}
for a fixed $C$ and all sufficiently large $d$. Indeed, by the
Berry--Esseen inequality the distribution function of $W_r/(\sigma_r\sqrt d)$
differs from the standard normal distribution function by at most
$C'\E_{\mu_r}|U_r-b_r|^3/(\sigma_r^3\sqrt d)\lesssim d^{-1/2}$.
The normal mass of $(-C/(\sigma_r\sqrt d),0]$ is at least
$cC/\sqrt d$ once $C/(\sigma_r\sqrt d)\le1$. First choose $C$ to
dominate the two distribution function errors, then take $d$ large.

Our choice of $r$ gives $\B_A=\{W_r\le0\}$, whence
$$
|\B_A|=Z_r^d e^{db_r}\E[e^{W_r}\one_{\{W_r\le0\}}]
\gtrsim d^{-1/2}Z_r^d e^{db_r}.
$$
This lower bound holds also for the bounded dimensions omitted from
\eqref{eq:be}. The cube $|y_i|\le r b_r^{1/q}$ lies in $\B_A$ and has
at least $(cr)^d$ points, whereas $Z_r e^{b_r}\le C'r$.

For any $\delta>0$ choose a nonnegative function $\Phi$ satisfying
\begin{equation}\label{eq:phi}
e^w\one_{\{w\le0\}}\le\Phi(w),\quad
\Phi(w)=\int_{-\delta}^{\delta}\omega(t)e^{itw}\,dt,\quad
\|\omega\|_\infty\lesssim_\delta 1.
\end{equation}
For example, let $0<2a<\delta$ and $H(w)=(\sin(aw)/(aw))^2$, with $H(0)=1$.
The sum $H(w)+H(w-\pi/(2a))$ is bounded below by $c_a/(1+w^2)$
since the squared numerators add to one. A suitable multiple of the sum
works, and convolution of two interval indicators gives the Fourier
representation. See Carneiro and Littmann \cite{CL} for extremal
majorants and Dong and Wang \cite{DW} for an application to tilted laws.

Multiplying \eqref{eq:phi} by the product probabilities and using the
cardinality bound yields
\begin{equation}\label{eq:dominate}
|M_A f|\lesssim K_r*|f|,\quad
K_r(y)=\sqrt d\,\mu_r^{\otimes d}(y)\Phi(W_r(y)).
\end{equation}
The freedom to take $\delta$ small will give uniform decay in $t$.

\subsection{Cancellation in one coordinate}
For $|\vartheta|\le\pi$ write $v=r|\vartheta|$, $u=\min(v^2,1)$ and
$$
a_r(\vartheta,t)=\E_{\mu_r}\left[\cos(k\vartheta)e^{it(U_r(k)-b_r)}\right].
$$
There are $c,\delta>0$ such that for $r\ge r_0$ and $|t|\le\delta$,
\begin{align}
|a_r(\vartheta,t)|&\le e^{-c(t^2+u)},\label{eq:gap}\\
|\D^j a_r(\vartheta,t)|&\lesssim_j t^2+u &&(j\ge1),\label{eq:zero}\\
|\D^j a_r(\vartheta,t)|&\lesssim_j (1+v)^{-1} &&(j\ge0),\label{eq:abel}\\
|\D^j(a_r(\vartheta,t)-a_r(0,t))|&\lesssim_j u &&(j\ge0).\label{eq:small}
\end{align}

To prove the derivative bounds, set $X_r=U_r-b_r$.
The identities $\D b_r=q(\sigma_r^2-b_r)$ and
$\D X_r=-q(X_r+\sigma_r^2)$ imply
$$
\D(\mu_r e^{itX_r})=q\left((1-it)X_r-it\sigma_r^2\right)\mu_r e^{itX_r}.
$$
Iterating this identity at fixed $\vartheta,t$ gives
$$
\D^j(\mu_r(k)e^{itX_r(k)})=Z_r^{-1}e^{-itb_r}P(U_r(k))e^{-(1-it)U_r(k)},
$$
where the degree and coefficients of $P$ are bounded in terms of $j$ for $|t|\le1$.
The variation in $k$ of the last two factors together is bounded by
$$
2\int_0^\infty \left|\frac{d}{dx}\left(P(x)e^{-(1-it)x}\right)\right|\,dx
\lesssim_j1,
$$
by monotonicity of $U_r$ on each half-line. Summation by parts gives
$C_j/(Z_r|1-e^{i\vartheta}|)\lesssim_j v^{-1}$ for $v>0$.
Combining this with the moment bound gives \eqref{eq:abel}, and
$|1-\cos(k\vartheta)|\le\min(2,k^2\vartheta^2/2)$ gives \eqref{eq:small}.

The two identities $a_r(0,0)=1$ and $\partial_t a_r(0,0)=i\E_{\mu_r}X_r=0$
hold for every $r$. Thus for $j\ge1$ the constant and linear Taylor
coefficients in $t$ of $\D^j a_r(0,t)$ both vanish. The moment estimates give
$|\partial_t^2\D^j a_r(0,t)|\lesssim_j1$. Taylor's formula and \eqref{eq:small}
prove \eqref{eq:zero}. This quadratic cancellation allows us to sum over
the coordinates on which a derivative falls.

By symmetry $a_r$ is the characteristic function of $(k/r,X_r)$ at
$(r\vartheta,t)$. Symmetry also gives $\E_{\mu_r}[(k/r)X_r]=0$.
Both variances are bounded below and the third absolute moments are bounded above.
Consequently
$$
|a_r(\vartheta,t)|^2
=1-v^2\E_{\mu_r}[(k/r)^2]-t^2\sigma_r^2+O((v+|t|)^3),
$$
which proves \eqref{eq:gap} for small $v+|t|$. For sufficiently large $v$
use \eqref{eq:abel}. On the intervening compact range $0<v_0\le v\le v_1$,
$|a_r(\vartheta,0)|$ stays uniformly below one. For bounded $r$ use
compactness and the positive masses at $0$ and $1$. If $r\to\infty$,
pass to a subsequence along which $r\vartheta$ converges. The Fourier
transform of the limiting density has modulus strictly less than one
at this nonzero frequency. The uniform bound for
$|\partial_t a_r|$ extends this gap to $|t|\le\delta$ after decreasing
$\delta$. Reducing $c$ gives \eqref{eq:gap} in all three ranges.

\subsection{The product estimate}
Set $v_i=r|\theta_i|$, $u_i=\min(v_i^2,1)$ and
$$
B=\sum_i u_i,\quad V=\max(1,v_1,\ldots,v_d),\quad
L=\left(\sum_i v_i^2\right)^{1/2}.
$$
By \eqref{eq:phi} and absolute integrability,
$$
m_r(\theta):=\widehat K_r(\theta)
=\sqrt d\int_{-\delta}^{\delta}\omega(t)\prod_i a_r(\theta_i,t)\,dt.
$$
For every integer $j\ge0$ we have
\begin{equation}\label{eq:prod}
\left|\D^j\prod_i a_r(\theta_i,t)\right|
\lesssim_j V^{-1}(1+dt^2+B)^j e^{-c(dt^2+B)}.
\end{equation}
For a related estimate for affine factors see \cite[Proposition~3.1]{MSWc}.
Here we reserve a coordinate where $v_i$ is maximal and use \eqref{eq:abel}
there in every term of the product rule, whatever its derivative order.
If $h$ other factors are differentiated, \eqref{eq:zero} contributes
one factor $C_j(t^2+u_i)$ for each of these distinct coordinates.
Their sum over choices is bounded by $C_j(dt^2+B)^h$.
Use \eqref{eq:gap} on the remaining factors. At most $j+1$ bounded
summands have been omitted from the exponent, which proves \eqref{eq:prod}.

We may now differentiate under the integral. Absorbing the polynomial
into the exponential and using $L^2\le V^2 B$ gives
$$
|\D^j m_r(\theta)|\lesssim_j
\frac{e^{-c' B}}{V}\sqrt d\int_\R e^{-c'dt^2}\,dt
\lesssim_j \frac1{1+L}.
$$
In particular the mass $m_r(0)$ and its derivatives are bounded.
Telescoping the product at $\theta$ against the product at zero, we use
\eqref{eq:small} on the difference and \eqref{eq:gap} on the other factors.
Hence, also when $d=1$,
$$
|m_r(\theta)-m_r(0)|\lesssim
B\sqrt d\int_{-\delta}^{\delta} e^{-c(d-1)t^2}\,dt
\lesssim B\le L^2.
$$
On $2^k\le r\le2^{k+1}$ we have $L\sim r s(\theta)\sim z=2^k s(\theta)$.
The difference $m_r(\theta)-m_r(0)e^{-z}$ is $O(z^2+z)$ for $z\le1$
and $O((1+z)^{-1}+e^{-z})$ for $z\ge1$. Its scale derivatives are bounded
since $z$ is fixed on this interval. Lemma~\ref{le:boot} applied to $K_r$
and the domination \eqref{eq:dominate} prove Proposition~\ref{pr:dense}.

\section{Product measures and representative balls}\label{sec:sparse}

For the rest of the proof take $A<\eta d$, where $0<\eta\le1/100$
will be fixed in terms of $q$. Let $n=\lfloor A\rfloor$. For $n=0$
the average is the identity. For $n\ge1$ work on a dyadic block
$N\le n<2N$, with $N$ a power of two. Fix an integer $B\ge2$.
Our goal on this block is a multiplier error of order $N^{-B}$.
We will choose $B$ in terms of $p$ in Section~\ref{sec:finish}.
All thresholds for $N$ may depend on $q,B$.

\subsection{Maximal estimates for perturbed products}
For $0<z<1$ define
$$
Z(z)=1+2\sum_{j\ge1}z^{j^q},\quad \pi_0=\frac1{Z(z)},\quad
\pi_j=\frac{2z^{j^q}}{Z(z)}\ (j\ge1),\quad
\rho=\sum_{j\ge1}j^q\pi_j.
$$
Here $\pi$ is the law of a magnitude. Each nonzero magnitude receives
either sign with probability $1/2$. The derivative of $\rho$ in $\log z$
is the variance of the energy. It is positive, and $\rho$ increases
from zero to infinity since the probability of every fixed finite set
tends to zero as $z\uparrow1$. Thus $z$ and $\pi_j$ are smooth functions of $\rho$.

Take $\eta$ small enough that $z_*=z(2\eta)\le1/2$. For $0<\rho\le2\eta$,
$a\ge0$ and integers $b\ge0$,
\begin{equation}\label{eq:moments}
\begin{aligned}
&z\sim\rho,\quad \pi_1\sim\rho,\quad
\sum_{j\ge2}j^a\pi_j\lesssim_{a,q}\rho^2,\\
&\sum_{j\ge1}j^a|(\rho\partial_\rho)^b\pi_j|
\lesssim_{a,b,q}\rho.
\end{aligned}
\end{equation}
Indeed $(z\partial_z)^b z^{j^q}=j^{qb}z^{j^q}$, and $j^q\ge j$ gives
$\sum_{j\ge2} j^{a+qb}z^{j^q}\lesssim_{a,b,q}z^2$.
The mean and variance of the energy are both $2z+O_q(z^2)$, with this
same error order for all fixed logarithmic derivatives of the remainders.
The identity $\rho\partial_\rho=(\rho/(z\partial_z\rho))z\partial_z$
gives the last bound since the ratio and its logarithmic derivatives
are bounded.

For $\theta\in\T^d$ write
$$
a_i=1-\cos\theta_i,\quad u_{ij}=\cos(j\theta_i)-1,\quad
\nu=\nu(\theta)=\rho\sum_i a_i=2\rho s(\theta)^2.
$$
The bound $|\sin(jx)|\le j|\sin x|$ gives $|u_{ij}|\le j^2 a_i$.
For an integer $J\ge1$ and $h_j\ge0$ with $\sum_{j=1}^J h_j\le1$ define
the product probability $P_{\rho,J,h}$ by
\begin{equation}\label{eq:pert}
\widehat P_{\rho,J,h}(\theta)
=\prod_{i=1}^d\left(1+\sum_{j=1}^J(\pi_j+\rho h_j)u_{ij}\right).
\end{equation}
Each coordinate assigns its remaining mass to the value $0$. Let $P_\rho^G$
denote the full product with $J=\infty$ and $h=0$.

\begin{lemma}\label{le:products}
For $1<p<\infty$ there exists $C_p$ such that, for every fixed $J,h$ as above,
$$
\left\|\sup_{0<\rho\le2\eta}|P_{\rho,J,h}f|\right\|_p
\lesssim_{p,q}\left(1+\sum_{j=1}^J j^2 h_j\right)^{C_p}\|f\|_p.
$$
For $P_\rho^G$ the same bound holds with the parenthesis replaced by one.
\end{lemma}

\begin{proof}
Write $D_h=1+\sum_{j=1}^Jj^2 h_j$ and set $D_h=1$ for the full product.
A factor $F_i$ in \eqref{eq:pert} satisfies
$$
1/2\le1-4\rho\le F_i\le1-\pi_1 a_i\le e^{-c_q\rho a_i}
$$
since $\sum_{j\ge1}\pi_j\le\rho$. By \eqref{eq:moments},
$|1-F_i|+|(\rho\partial_\rho)^b F_i|\lesssim_{b,q}D_h\rho a_i$
for $b\ge1$. Consequently $|1-\prod_i F_i|\lesssim_q D_h\nu$ and
$$
\left|(\rho\partial_\rho)^b\prod_i F_i\right|
\lesssim_{b,q} e^{-c_q\nu}\sum_{l=1}^b(D_h\nu)^l\quad(b\ge1).
$$
Indeed, when $l$ distinct factors are differentiated we may divide by
these factors at a cost at most $2^l$ and keep the whole product.
This also applies to the full law by absolute convergence in \eqref{eq:moments}.

Take $r=\sqrt\rho$ in Lemma~\ref{le:boot}. On $2^k\le r\le2^{k+1}$
we have $\nu\sim (2^k s)^2$. For $2^ks\le1$ compare the product and the
Poisson multiplier to one, and for $2^ks\ge1$ use the exponential bounds
on both. Since $r\partial_r=2\rho\partial_\rho$, we can take
$H=C_{m,q}D_h^m$ in the lemma. Interpolating with the probability bound
at infinity gives the result for $p>2$.
\end{proof}

\subsection{Grouping balls by cardinality}
There are finitely many distinct balls for $n\le A<n+1$.
Each contains all signed permutations of the vector with $n$ ones and
$d-n$ zeros, and each lies in the $\ell^1$ ball of radius $n$ by
$|k|\le |k|^q$ on $\Z$. Thus
\begin{equation}\label{eq:count}
2^n\binom dn\le|\B_A|\le
\sum_{s=0}^n 2^s\binom ds\binom ns
\le 2^n\binom dn\exp\left(\frac{n^2}{2(d-n)}\right).
\end{equation}
For a support of size $s$, there are $\binom ns$ ordered lists of
positive magnitudes with sum at most $n$. The ratio of the summand
with $s=n-l$ to the last summand is
$$
2^{-l}\binom nl\prod_{i=0}^{l-1}\frac{n-i}{d-n+i+1}
\le\frac1{l!}\left(\frac{n^2}{2(d-n)}\right)^l.
$$
For bounded $n$ we may dominate all the averages in each interval
by a fixed multiple of the largest ball average of $|f|$, since $n<\eta d$.
This leaves finitely many contractions, with a bound depending on the
chosen threshold for $n$.

For large $N$ we select at most $C_B\log(2N)$ representatives per $n$,
always within $A<\eta d$. If $d>n^{B+4}$, the last exponential in
\eqref{eq:count} is $1+O_B(N^{-B-2})$, so the largest ball suffices.
If $d\le n^{B+4}$, then
$$
|\B_{n+1}|\le(1+2d(n+1))|\B_n|.
$$
To see this, set the first nonzero coordinate of a point of
$\B_{n+1}\setminus\B_n$ to zero. This removes at least one unit of energy.
The new point, the position and the signed value recover the original
point. Now group balls according to $2^a\le|\B_A|<2^{a+1}$ and take the
largest ball in each nonempty group. The bound on the ratio of cardinalities
gives the stated number of groups. In both cases, nesting yields
$|M_A f|\le2 M_{A'}|f|$ for a representative $A'$ in the same interval.

\subsection{Concentration of coordinate multiplicities}
For every representative set $\rho=n/d$ and choose the associated $z$.
For $y\in\Z^d$ let $m_j(y)$ count the coordinates with $|y_i|=j$, $j\ge1$.
Set $J=\lceil C_{q,B}\log(2N)\rceil$ with a constant chosen below.
A multiplicity vector is called typical if
\begin{equation}\label{eq:typical}
\begin{aligned}
&m_j=0\quad(j>J),\quad |m_j-d\pi_j|\le C_qN^{5/8}\quad(1\le j\le J),\\
&m_1\ge c_q n,\quad \sum_{j\ge1}m_j\le n.
\end{aligned}
\end{equation}

\begin{lemma}\label{le:typical}
The proportion of atypical points in every representative ball is
$O_{q,B}(N^{-B})$. With the same choice of $J$,
$\|P_{\rho,J,0}-P_\rho^G\|_1\lesssim_{q,B}N^{-B}$.
\end{lemma}

\begin{proof}
For $d>n^{B+4}$ the orbit of $n$ ones has relative mass
$1-O_B(N^{-B-2})$ by \eqref{eq:count}. It is typical since
$n-d\pi_1=d\sum_{j\ge2}j^q\pi_j\lesssim_q n^2/d$.

Suppose $d\le n^{B+4}$. Take independent magnitudes $X_i$ of law $\pi$
and assign independent uniform signs to get a vector $Y$. Write
$S=\sum_i X_i^q$. Then $\E S=n$, $\Var S\sim n$ and
$\E|X_i^q-\rho|^3\lesssim_q\rho$ by \eqref{eq:moments}.
The Berry--Esseen error for the standardized sum is at most
$C_q d\rho/n^{3/2}=C_q n^{-1/2}$. The comparison with the normal
distribution in \eqref{eq:be} therefore gives a fixed $C_0=C_0(q)$ with
$\Prob(n-C_0<S\le n)\gtrsim_q n^{-1/2}$.

The probability of each signed point $y$ is $z^{\sum_i|y_i|^q}/Z(z)^d$.
For $E\subset\B_A$ and $n\le A<n+1$, it follows that
$$
|\B_A|\ge Z(z)^d z^{-n+C_0}\Prob(n-C_0<S\le n),\quad
|E|\le Z(z)^d z^{-n-1}\Prob(Y\in E).
$$
In particular, $z\gtrsim_q n/d\ge n^{-B-3}$ gives
\begin{equation}\label{eq:transfer}
\frac{|E|}{|\B_A|}\lesssim_q \sqrt n\,z^{-C_0-1}\Prob(Y\in E)
\lesssim_{q,B} N^H\Prob(Y\in E),\quad
H=\tfrac12+(B+3)(C_0+1).
\end{equation}

Under the product law the probability of any magnitude larger than $J$
is at most $d\sum_{j>J}\pi_j\lesssim_q n z_*^J$.
For $j\le J$, $m_j(Y)$ is binomial with mean $d\pi_j\le n$.
Bernstein's inequality gives
$$
\Prob(|m_j(Y)-d\pi_j|>N^{5/8})
\le 2\exp\left(-\frac{N^{5/4}}{2(n+N^{5/8}/3)}\right)
\le 2e^{-cN^{1/4}}.
$$
Outside these deviations $m_1\ge c_qn$ for large $N$, since $\pi_1\sim\rho$.
The last condition in \eqref{eq:typical} is automatic \emph{inside the ball},
where the support size is an integer strictly below $n+1$.
Applying \eqref{eq:transfer} to the atypical part $E$ of the ball gives
$$
\frac{|E|}{|\B_A|}\lesssim_{q,B}N^H(nz_*^J+J e^{-cN^{1/4}}).
$$
Choose $C_{q,B}>(H+B+2)/|\log z_*|$. This proves the first assertion.
In either dimension range replace each magnitude above $J$ by zero.
The resulting coupling gives
\begin{equation}\label{eq:truncate}
\|P_{\rho,J,0}-P_\rho^G\|_1\le2d\sum_{j>J}\pi_j
\lesssim_q n z_*^J\lesssim_{q,B} N^{-B}. \qedhere
\end{equation}
\end{proof}

\section{Fourier multipliers of signed permutation orbits}\label{sec:orbit}

Fix a representative and condition on a typical vector
$m=(m_1,\ldots,m_J,0,\ldots)$ of positive probability. Specifying all
multiplicities fixes a single orbit under permutations and sign changes.
The conditional law is uniform on that orbit. Let $Y_1,\ldots,Y_d$ be
a random permutation of the list with $m_j$ copies of $j$ and all
remaining entries zero. Averaging over the signs gives the orbit multiplier
$$
T_m(\theta)=\E\prod_{i=1}^d\cos(Y_i\theta_i).
$$
This representation also occurs in the work of Niksi\'nski and Wr\'obel
\cite{NW} on balls and spheres of small Euclidean radius. Here the number
$J$ of permitted magnitudes grows with $N$.

Write $\hh=(\pi,\ldots,\pi)$ and $\varepsilon_m=(-1)^{\sum_j j m_j}$.
The identity $\cos(j(\theta_i+\pi))=(-1)^j\cos(j\theta_i)$ gives
$$
T_m(\theta+\hh)=\varepsilon_m T_m(\theta),\quad
\nu(\theta)+\nu(\theta+\hh)=2n.
$$
In particular, $|T_m(\hh)|=1$ even when the orbit contains many
nonzero coordinates. The sign $\varepsilon_m$ can vary from orbit to
orbit in a single ball.

\subsection{Decay away from the two frequencies}
We prove that
\begin{equation}\label{eq:decay}
|T_m(\theta)|\le\exp\left(-c_q\min\{\nu(\theta),\nu(\theta+\hh)\}\right).
\end{equation}
By the parity identity we may suppose $\sum_i c_i\ge0$, where
$c_i=\cos\theta_i$. Then $\nu(\theta)\le\nu(\theta+\hh)$.

Give the entries in the list distinct labels. Pair each one with a
different zero, which is possible since there are at least $d-n$ zeros.
Place the labels by a uniform permutation, then swap the two members of
each pair independently with probability $1/2$. This preserves the
uniform law. For a pair at $i,j$ averaging over the swap replaces its
contribution by $(c_i+c_j)/2$. Bound all unpaired factors by one in modulus.

Expose the positions of the $m_1$ ones before the swaps. Conditional on
these positions, draw the positions of their paired zeros successively
without replacement. Initially at least $d/3$ positions satisfy $c_j\ge-1/2$,
since otherwise $\sum_j c_j<0$. Before any draw fewer than $2\eta d$
positions have been removed. Thus the conditional probability of
$c_j\ge-1/2$ is at least $1/4$. On this event
$$
1-\frac{|c_i+c_j|}{2}\ge
\begin{cases}
(1-c_i)/2,& c_i+c_j\ge0,\\
1/4,& c_i+c_j<0
\end{cases}
\ \ge\frac{1-c_i}{8}.
$$
Taking conditional expectations from the last draw back to the first
bounds the product of the absolute pair factors in expectation by
$\prod_{i\in I}(1-(1-c_i)/32)$, where $I$ is the set of first positions.
This is a uniform $m_1$-element subset. Maclaurin's inequality for
elementary symmetric means gives
$$
|T_m(\theta)|\le
\left(1-\frac1{32d}\sum_i(1-c_i)\right)^{m_1}
\le e^{-c_q\nu(\theta)},
$$
since $m_1\ge c_q n$. This proves \eqref{eq:decay}.

\subsection{Centered sampling moments}
For $x=(x_1,\ldots,x_J)$ define
$$
F_\theta(x)=\prod_{i=1}^d\left(1+\sum_{j=1}^J x_j u_{ij}\right).
$$
The multiplier in \eqref{eq:pert} is the value of
$F_\theta$ at $\pi^{[J]}+\rho h$, where $\pi^{[J]}=(\pi_1,\ldots,\pi_J)$.
For sampling without replacement we use a linear functional in place of evaluation.
For a multi-index $\alpha\in\Z_{\ge0}^J$ with $|\alpha|=\sum_j\alpha_j\le d$ set
$$
\mathcal L_m(x^\alpha)=\frac{\prod_{j=1}^J(m_j)_{\alpha_j}}{(d)_{|\alpha|}},
\quad (a)_l=\prod_{i=0}^{l-1}(a-i),\quad (a)_0=1,
$$
and extend by linearity. This ratio is the probability that a prescribed
list of $|\alpha|$ positive magnitudes occurs in specified distinct positions.
Expanding the product of cosines as a product of ones plus increments
therefore gives $T_m(\theta)=\mathcal L_m(F_\theta)$.

Expand about the \emph{same} vector $\pi^{[J]}$ for all orbits with the
given value of $n$. Define
\begin{equation}\label{eq:poly}
F_\theta(\pi^{[J]}+\rho t)=\sum_{|\alpha|\le d} b_\alpha(\theta)t^\alpha,
\quad L_\alpha=\mathcal L_m\left(
\left(\frac{x-\pi^{[J]}}{\rho}\right)^\alpha\right).
\end{equation}
Then $T_m=\sum_\alpha L_\alpha b_\alpha$ and $L_0=1$.
For example, with $r_j=m_j/d$ and $e_j$ the $j$-th unit vector,
$$
\rho L_{e_j}=r_j-\pi_j,\quad
\rho^2 L_{e_j+e_k}=(r_j-\pi_j)(r_k-\pi_k)
-\frac{r_j\one_{\{j=k\}}-r_jr_k}{d-1}.
$$
The second term records the effect of drawing two distinct positions.
The next lemma controls the corresponding terms of all required orders.

\begin{lemma}\label{le:moment}
For $0\le l\le d$,
\begin{align}
\sum_{|\alpha|=l}|b_\alpha(\theta)|&\le(C J^3\nu)^l/l!,\label{eq:coeff}\\
|L_\alpha|&\le2^l\quad (|\alpha|=l).\label{eq:rough}
\end{align}
For $1\le l=|\alpha|\le(\log(2N))^5$ and all sufficiently large $N$,
\begin{equation}\label{eq:strong}
|L_\alpha|\le2l!(C_qN^{-3/8})^l.
\end{equation}
\end{lemma}

\begin{proof}
In forming a term of degree $l$ choose $l$ distinct factors. In factor $i$
the sum of the absolute linear coefficients is at most
$\rho\sum_{j\le J}j^2a_i\le C\rho J^3 a_i$ and the constant term has
modulus at most one. Summing over the subsets gives \eqref{eq:coeff}
because each subset occurs $l!$ times in the ordered sum.
For any $b$ specified positions the probability of prescribed positive
labels there is at most
$(\sum_jm_j)_b/(d)_b\le(n/d)^b=\rho^b$.
Expanding the centered monomial and using $\pi_j\le\rho$ on the
remaining factors proves \eqref{eq:rough}.

For \eqref{eq:strong} fix the population list $y_1,\ldots,y_d$.
Choose $j_1,\ldots,j_l$ with multiplicities $\alpha$ and set
$g_a(i)=\one_{\{y_i=j_a\}}-\pi_{j_a}$. From sampling at distinct positions,
$$
(d)_l\rho^l L_\alpha
=\sum_{i_1,\ldots,i_l\ {\rm distinct}}\prod_{a=1}^l g_a(i_a).
$$
The right hand side is equal to
\begin{equation}\label{eq:mobius}
\sum_{\mathcal P}\prod_{U\in\mathcal P}
\left[(-1)^{|U|-1}(|U|-1)!\sum_{i=1}^d\prod_{a\in U}g_a(i)\right],
\end{equation}
where $\mathcal P$ runs over partitions of $\{1,\ldots,l\}$.
Indeed each block $U$ supports $(|U|-1)!$ cycles of sign
$(-1)^{|U|-1}$. After expansion the coefficient of a given tuple is the
sum of the signs of the permutations preserving each class of equal indices.
If two indices coincide, composing with a transposition in that class
cancels the sum. Otherwise the identity alone contributes. The same
cycle count shows that the absolute combinatorial weights sum to $l!$.

A singleton gives an inner sum $m_{j_a}-d\pi_{j_a}$ of modulus at most
$C_q N^{5/8}$. For a larger block, $|g_a|\le1$ and
$\sum_i|g_a(i)|\le m_{j_a}+d\pi_{j_a}\le2n$ bound the inner sum by $2n$.
With $b$ singletons there are at most $(l-b)/2$ larger blocks, so
the product of the absolute inner sums is at most
$$
C_q^l N^{5b/8+(l-b)/2}\le C_q^l N^{5l/8}.
$$
In the stated range of $l$, $(d)_l/d^l\ge1-l(l-1)/(2d)\ge1/2$ for
large $N$ since $d\ge N$. Dividing by $(d)_l\rho^l\ge n^l/2$ proves
\eqref{eq:strong}.
\end{proof}

\subsection{A uniform approximation on the torus}
Set $K=4B+8$ and $Q_m(\theta)=\sum_{|\alpha|\le K}L_\alpha b_\alpha(\theta)$.
We show that, uniformly in the typical orbit and in $\theta$,
\begin{equation}\label{eq:both}
T_m(\theta)=Q_m(\theta)+\varepsilon_m Q_m(\theta+\hh)+O_{q,B}(N^{-B}).
\end{equation}

First consider $Q_m$ away from zero. The unselected constant factors
in the proof of \eqref{eq:coeff} contribute exponential decay. Indeed
the product of all $d$ constant factors is bounded by $e^{-c_q\nu}$.
Omitting $l$ of them costs at most $2^l$, since each is at least $1/2$.
For $l\le K$ this gives
$$
\sum_{|\alpha|=l}|b_\alpha(\theta)|
\le 2^K e^{-c_q\nu}(C J^3\nu)^l/l!.
$$
Using \eqref{eq:rough} and absorbing the powers of $\nu$ in half the
exponential, we get $|Q_m|\lesssim_{q,B}(1+J)^{3K}e^{-c_q\nu/2}$.
Fix $C_1=C_1(q,B)$ large enough that $Q_m=O_{q,B}(N^{-B})$ whenever
$\nu>C_1\log(2N)$, and that \eqref{eq:decay} gives the same bound for
$T_m$ when both $\nu(\theta)$ and $\nu(\theta+\hh)$ exceed this threshold.

Now assume $\nu\le C_1\log(2N)$. For $K<l\le(\log(2N))^5$,
\eqref{eq:coeff} and \eqref{eq:strong} give
$$
\sum_{|\alpha|=l}|L_\alpha b_\alpha|
\le 2(C_q J^3\nu N^{-3/8})^l\le2N^{-l/4}
$$
once $N$ is sufficiently large. The sum is $O_{q,B}(N^{-(K+1)/4})$.
For the remaining degrees, \eqref{eq:rough} and $l!\ge(l/e)^l$
give a bound $(C J^3\nu/l)^l\le(C_{q,B}/\log(2N))^l$.
The tail from $l>(\log(2N))^5$ is $O_{q,B}(N^{-B})$.
Thus $T_m=Q_m+O_{q,B}(N^{-B})$ when $\nu(\theta)\le C_1\log(2N)$.
Since $\nu(\theta)+\nu(\theta+\hh)=2n\ge2N$, the two regions are
disjoint for large $N$. The parity identity gives the expansion in
the second region, and the preceding decay bounds prove \eqref{eq:both}
on the complement.

\section{From the orbit expansion to the maximal inequality}\label{sec:finish}

\subsection{Finite differences in the step probabilities}
The expansion \eqref{eq:both} gives a small multiplier error.
To interpolate down to $p$ close to one, we also need a bound for the
absolute mass of the error kernel. We approximate the low-order
coefficients $b_\alpha$ by linear combinations of probability multipliers.
Jin and Su \cite[Lemma~6.5]{JS} used finite differences at nearby
Gaussian scales. Here we vary the probabilities of individual step lengths.

Let $D=K+8B+8$ and $\tau=N^{-1/8}$. For $1\le l=|\alpha|\le K$,
write $I=\supp\alpha$. In \eqref{eq:poly} set $t_j=0$ for $j\notin I$
and let $0\le t_j\le D\tau$ for $j\in I$. Throughout this box
$$
\sum_{j\in I}t_j\le\sum_{j\in I}j^2t_j\le KDJ^2\tau\le1
$$
for large $N$. Thus every value is the multiplier of a probability
kernel in \eqref{eq:pert}, with the constant in Lemma~\ref{le:products}
bounded independently of $J$.

For $|\lambda|=b\le D+1$ we have
$$
\left|\partial_t^\lambda F_\theta(\pi^{[J]}+\rho t)\right|
\lesssim_{b,q}(1+J)^{2b}(1+\nu)^b e^{-c_q\nu}.
$$
Indeed, the differentiated factors must be distinct since each is
affine. Each derivative on factor $i$ contributes at most $\rho J^2 a_i$.
The remaining factors give exponential decay at a cost at most $2^b$,
as in Section~\ref{sec:orbit}.

Interpolate in each active variable on $0,\tau,\ldots,D\tau$ and
extract the coefficient of $t^\alpha$. Extending $\beta$ by zero off $I$ gives
\begin{equation}\label{eq:diff}
b_\alpha(\theta)=\tau^{-l}
\sum_{\beta\in\{0,\ldots,D\}^{I}} c_{\alpha,\beta}
\widehat P_{\rho,J,\tau\beta}(\theta)
+O_{D,K,q}\left((1+J)^{2(D+1)}\tau^{D+1-l}\right).
\end{equation}
Let $\ell_a$ be the Lagrange basis polynomial at $a$ for the nodes $0,\ldots,D$.
Writing $[x^s]$ for coefficient extraction, we have
$$
c_{\alpha,\beta}=\prod_{j\in I}\left([x^{\alpha_j}]\ell_{\beta_j}(x)\right),
\quad \sum_\beta|c_{\alpha,\beta}|\le C_{D,K}.
$$
To estimate the error subtract the Taylor polynomial of total degree
$D$ at the origin. Tensor interpolation reproduces this polynomial.
Along each line segment from zero to a node the derivative estimate
bounds the remainder by $C_{D,K,q}(1+J)^{2(D+1)}\tau^{D+1}$, since
$|I|\le K$ and $(1+\nu)^{D+1} e^{-c_q\nu}$ is bounded. The true
coefficient of the remainder at degree $l$ is zero. Rescaling the
interpolating polynomial costs $\tau^{-l}$, proving \eqref{eq:diff}.

For $1\le|\alpha|=l\le K$, \eqref{eq:strong} gives
\begin{equation}\label{eq:cost}
|L_\alpha|\tau^{-l}\lesssim_{q,K}N^{-3l/8}N^{l/8}=N^{-l/4}.
\end{equation}
There are at most $C_{D,K}(1+J)^K$ pairs $(\alpha,\beta)$.
Using even the rough bound \eqref{eq:rough}, the total error after
multiplication by $L_\alpha$ is at most
$$
C_{q,B}(1+J)^{K+2(D+1)}N^{-(D+1-K)/8}
=C_{q,B}(1+J)^{K+2(D+1)}N^{-B-9/8}
\lesssim_{q,B} N^{-B}.
$$
For $b_0=\widehat P_{\rho,J,0}$ use \eqref{eq:truncate} to restore the
full product $\widehat P_\rho^G$.

\subsection{A common family for each block}
Define $\mathcal U f(x)=(-1)^{\sum_i x_i}f(x)$ and write $T^{[0]}=T$,
$T^{[1]}=\mathcal U T\mathcal U$ for a convolution operator $T$.
The latter has multiplier $\widehat T(\theta+\hh)$.
Let $\Lambda_N$ consist of the pairs $(\alpha,\beta)$ in \eqref{eq:diff}
for $1\le|\alpha|\le K$. Both $\Lambda_N$ and the vectors $\tau\beta$
are fixed throughout the block, regardless of $n$, the representative
ball and the orbit.

\begin{proposition}\label{pr:models}
For each representative $A$ in a sufficiently large block, with
$\rho=\lfloor A\rfloor/d$, we have
\begin{equation}\label{eq:models}
M_A=\sum_{e=0}^1 a_{A,e}(P_\rho^G)^{[e]}
+\sum_{e=0}^1\sum_{(\alpha,\beta)\in\Lambda_N}
a_{A,e,\alpha,\beta}(P_{\rho,J,\tau\beta})^{[e]}+E_A,
\end{equation}
where $|a_{A,e}|\le1$, $|a_{A,e,\alpha,\beta}|\lesssim_{q,B}N^{-|\alpha|/4}$
and the convolution kernel $E_A$ satisfies
\begin{equation}\label{eq:error}
\|\widehat E_A\|_\infty\lesssim_{q,B}N^{-B},\quad
\|E_A\|_1\lesssim_{q,B}1.
\end{equation}
\end{proposition}

\begin{proof}
Let $w_A(m)$ be the proportion of the ball on the orbit $m$.
Average \eqref{eq:both} over the typical orbits, retaining the original
weights $w_A(m)$. The omitted multipliers contribute $O_{q,B}(N^{-B})$
by Lemma~\ref{le:typical}. Substitution of \eqref{eq:diff} and the
replacement of $b_0$ above yield \eqref{eq:models}, with
$$
\begin{aligned}
a_{A,e}&=\sum_{m\ {\rm typical}}w_A(m)\varepsilon_m^e,\\
a_{A,e,\alpha,\beta}
&=c_{\alpha,\beta}\tau^{-|\alpha|}
\sum_{m\ {\rm typical}}w_A(m)\varepsilon_m^e L_\alpha(m).
\end{aligned}
$$
Here $L_\alpha(m)$ denotes the moment in \eqref{eq:poly}.
Since the weights sum to at most one, \eqref{eq:cost} bounds the
coefficients and all multiplier errors retain their stated order.
Each product kernel, including its parity modulation, has absolute
mass one. Subtracting the two sums in \eqref{eq:models} from $M_A$
therefore gives $\|E_A\|_1\le3+C_{q,B}(1+J)^K N^{-1/4}\lesssim_{q,B}1$.
\end{proof}

\subsection{Taking the supremum}
\begin{proof}[Proof of Theorem~\ref{th:main}]
The case $p=\infty$ follows from the mass of each ball average.
Fix $1<p<\infty$ and choose the integer $B\ge2$ so that
$$
B\gamma>2,\quad \gamma=\min\{2/p,2-2/p\}.
$$
Fix $\eta$ as in Section~\ref{sec:sparse}. Proposition~\ref{pr:dense}
handles $A\ge\eta d$. Below this threshold bounded $n$ have been treated
in \eqref{eq:count}. For the remaining balls it suffices by positivity
to estimate the representative averages on $|f|$. We apply Proposition~\ref{pr:models}.

Let $\mathcal R_N$ denote the representatives in the block $N\le n<2N$.
By Young's inequality and Plancherel, \eqref{eq:error} bounds the operator
norm of $E_A$ by $C_{q,B}$ on $\ell^1$ and $\ell^\infty$, and by
$C_{q,B}N^{-B}$ on $\ell^2$. Interpolation gives
$\|E_A f\|_p\lesssim_{p,q,B}N^{-B\gamma}\|f\|_p$.
There are at most $C_B N\log(2N)$ representatives. Thus
$$
\left\|\max_{A\in\mathcal R_N}|E_A f|\right\|_p
\le\left(\sum_{A\in\mathcal R_N}\|E_A f\|_p^p\right)^{1/p}
\lesssim_{p,q,B}(N\log(2N))^{1/p}N^{-B\gamma}\|f\|_p.
$$

For each $(\alpha,\beta)\in\Lambda_N$ we can take the supremum in $\rho$
before summing over the perturbations. By Lemma~\ref{le:products} and
$\sum_j j^2\tau\beta_j\le1$, the norm of that supremum is at most
$C_{p,q}\|f\|_p$ for either modulation, since $|\mathcal U f|=|f|$.
The maximal contribution of the second sum in \eqref{eq:models} on this
block is therefore bounded in $\ell^p$ by
$$
C_{p,q,B}N^{-1/4}(1+\log(2N))^K\|f\|_p.
$$
Both block estimates are summable over dyadic $N$.

The first sum in \eqref{eq:models} carries no decay in $N$.
Here the restoration of the full product is essential. Over \emph{all}
blocks its absolute value is bounded by
$$
\sup_{0<\rho\le2\eta}|P_\rho^G f|
+\sup_{0<\rho\le2\eta}|P_\rho^G(\mathcal U f)|.
$$
Applying Lemma~\ref{le:products} to each input completes
the estimate. All auxiliary parameters now depend only on $p$ and $q$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small

\bibitem{BMSW} J. Bourgain, M. Mirek, E.~M. Stein and B. Wr\'obel,
Dimension-free estimates for discrete Hardy--Littlewood averaging operators over the cubes in
$\Z^d$, Amer. J. Math. \textbf{141} (2019), 857--905.

\vspace{-0.3cm}

\bibitem{CL} E. Carneiro and F. Littmann,
Entire approximations for a class of truncated and odd functions,
J. Fourier Anal. Appl. \textbf{19} (2013), 967--996.

\vspace{-0.3cm}

\bibitem{DW} Z. Dong and R. Wang, Note on distribution of $L(1,\chi_d)$,
\arx{2612.28820v1}.

\vspace{-0.3cm}

\bibitem{HNW} M. Hormozi, J. Niksi\'nski and B. Wr\'obel,
Dimension-free estimates for full discrete maximal functions associated with Euclidean
balls and spheres, \arx{2609.10763v1}.

\vspace{-0.3cm}

\bibitem{JS} K. Jin and Q. Su, Full-radius dimension-free maximal inequalities for
discrete Euclidean balls, \arx{2609.08433v3}.

\vspace{-0.3cm}

\bibitem{KMPW} D. Kosz, M. Mirek, P. Plewa and B. Wr\'obel,
Some remarks on dimension-free estimates for the discrete Hardy--Littlewood maximal functions,
Israel J. Math. \textbf{254} (2023), 1--38.

\vspace{-0.3cm}

\bibitem{KNW} D. Kosz, J. Niksi\'nski and B. Wr\'obel,
Uniform estimates for Delannoy numbers and dimension-free estimates for discrete
maximal functions over cross-polytopes, \arx{2604.15844v1}.

\vspace{-0.3cm}

\bibitem{Mao} S.-C. Mao, Dimension-free estimates for the full discrete Euclidean
ball maximal function, \arx{2609.10083v2}.

\vspace{-0.3cm}

\bibitem{MNSW} M. Mirek, J. Niksi\'nski, T.~Z. Szarek and B. Wr\'obel,
Dimension-free bounds for Hardy--Littlewood maximal functions over unconditional
convex bodies, \arx{2612.25621v1}.

\vspace{-0.3cm}

\bibitem{MSZ} M. Mirek, E.~M. Stein and P. Zorin-Kranich,
A bootstrapping approach to jump inequalities and their applications,
Anal. PDE \textbf{13} (2020), 527--558.

\vspace{-0.3cm}

\bibitem{MSWg} M. Mirek, T.~Z. Szarek and B. Wr\'obel,
Dimension-free estimates for discrete maximal functions related to normalized sampled
Gaussians, J. Funct. Anal. \textbf{292} (2027), Paper No. 111704.

\vspace{-0.3cm}

\bibitem{MSWc} M. Mirek, T.~Z. Szarek and B. Wr\'obel,
Dimension-free estimates for discrete maximal functions over cubes in $\Z^d$,
\arx{2609.24030v1}.

\vspace{-0.3cm}

\bibitem{N1} J. Niksi\'nski,
Remark on dimension-free estimates for discrete maximal functions over $\ell^q$ balls:
Small dyadic scales, Bull. Lond. Math. Soc. \textbf{58} (2026), Paper No. e70220.

\vspace{-0.3cm}

\bibitem{N2} J. Niksi\'nski, High-dimensional discrete $1$-symmetric convex bodies and
dimension-free estimates for maximal functions, \arx{2608.17302v1}.

\vspace{-0.3cm}

\bibitem{NW} J. Niksi\'nski and B. Wr\'obel,
Dimension-free estimates for discrete maximal functions and lattice points in
high-dimensional spheres and balls with small radii, J. Math. Pures Appl. (9)
\textbf{214} (2026), Paper No. 103955, 60 pp.
\end{thebibliography}
\end{document}